\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pointwise oscillations and the spectrum of growth exponents of groups},
  pdfauthor={Yutong Zhang and Yaoran Yang}}
\newtheorem{mainthm}{Theorem}

\newtheorem{plusThm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\Gm}{G_\omega}
\DeclareMathOperator{\Diag}{Diag}
\DeclareMathOperator{\Alt}{Alt}
\allowdisplaybreaks[1]

\title[Pointwise oscillations and growth exponents]{Pointwise oscillations and the spectrum\\ of growth exponents of groups}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu 610064, China}
\date{}
\subjclass[2020]{Primary 20F69. Secondary 20F65, 20E26}
\keywords{Intermediate growth, Grigorchuk groups, diagonal products, permutational wreath products, growth exponents}

\begin{document}
\begin{abstract}
Let $\gamma$ be the standard growth function of a Grigorchuk group of
intermediate growth. For positive functions $F$ and $q$ with
$F/\gamma\to\infty$, $\log F(n)=o(n)$ and $q\to\infty$, we construct a
group with growth function $h$ such that $\gamma\le h$ everywhere and
$h<F$ eventually. Each of the inequalities $h<q\gamma$ and $h\ge F/2$
holds infinitely often. This removes condition (vi) from the oscillation
theorem of Kassabov and Pak. We also realize every pair
$3/4\le a\le b\le1$ as the lower and upper growth exponents of a
residually finite group of intermediate growth. For each fixed exponent
in $[3/4,1]$, the construction gives a continuum of pairwise
incomparable growth functions.
\end{abstract}
\maketitle

\section{Introduction}

For a group $H$ with a finite generating tuple $S$, write
$\gamma_{H,S}(n)=|B_{H,S}(n)|$ for the cardinality of the ball of
radius $n$ in the word metric associated with $S\cup S^{-1}$. We omit
$S$ when the marking is understood. All logarithms are natural unless a
base is indicated, and $\N$ denotes the positive integers.

Word metrics from two finite generating sets are bi-Lipschitz equivalent.
In the oscillation problem of Kassabov and Pak
\cite[Theorem~2.3]{KP}, all comparisons use a single generating set and the same radius on
both sides of each inequality.

\begin{mainthm}\label{thm:A}
Let $\gamma$ be the growth function of a Grigorchuk group $\Gm$ of
intermediate growth with its standard marking $(a,b,c,d)$. Suppose that
$F,q\colon\N\to(0,\infty)$ satisfy
\[
  F(n)/\gamma(n)\longrightarrow\infty,\qquad
  \log F(n)=o(n),\qquad q(n)\longrightarrow\infty.
\]
There is a finitely generated marked group with growth function $h$
satisfying
\[
\begin{aligned}
 \gamma(n)&\le h(n) &&\text{for every }n,\\
 h(n)&<F(n) &&\text{for all sufficiently large }n,\\
 h(n)&<q(n)\gamma(n) &&\text{for infinitely many }n,\\
 h(n)&\ge F(n)/2 &&\text{for infinitely many }n.
\end{aligned}
\]
\end{mainthm}

We construct this group as a diagonal product of $\Gm$ and finite $2$-groups.
Each finite factor admits a series of quotients in which successive
kernels have order two. Passing to the next quotient at most doubles
every ball. At the first step where one ball reaches $F/2$, all the
large balls therefore still have cardinality less than $F$. For the
first Grigorchuk group, Theorem~\ref{thm:plus} gives
$\limsup h(n)/F(n)=1$ under two additional assumptions on $F$.

For an infinite finitely generated group $H$, its lower and upper
growth exponents are the liminf and limsup of
\[
 \frac{\log\log\gamma_H(n)}{\log n}.
\]
Both exponents are independent of the finite generating set.

\begin{mainthm}\label{thm:B}
For every $3/4\le a\le b\le1$ there is a finitely generated, residually
finite group $\Lambda$ of intermediate growth such that
\[
 \liminf_{n\to\infty}\frac{\log\log\gamma_\Lambda(n)}{\log n}=a,\qquad
 \limsup_{n\to\infty}\frac{\log\log\gamma_\Lambda(n)}{\log n}=b.
\]
In particular, every $\beta\in[3/4,1]$ occurs as a limit.
\end{mainthm}

Let $\eta\in(0,1)$ satisfy $\eta^3+\eta^2+\eta=2$ and put
\[
 \alpha_0=\frac{\log 2}{\log(2/\eta)}\simeq 0.7674.
\]
Brieussel \cite[Theorem~1.1]{Brieussel} realized the pairs with
$\alpha_0\le a\le b\le1$. Bartholdi, Ionin, Kuzminskiy, Mikhailov,
Nekrashevych and Zheng \cite[Theorem~4.4]{BIKMNZ} constructed a group
of intermediate growth with upper growth exponent at most $3/4$.
We use their finite graphs to obtain both bounds on the growth
exponents. In a permutational wreath product we place two generating
subgroups at two vertices. The rate at which trajectories alternate
between these vertices controls both the total length of the base
coordinates and the cost of prescribing them independently.
Theorem~\ref{thm:profile} uses these estimates to prescribe
$\log\log\gamma_\Lambda(n)$ up to $o(\log n)$.

\subsection{The question of Kassabov and Pak}
We recall the first five hypotheses of \cite[Theorem~2.3]{KP}.
The functions $f_1,f_2,g_1,g_2$ take positive integer values on the
positive integers.
\begin{enumerate}
\item[(i)] For $i=1,2$, the function $f_i$ is increasing and
subexponential, and $n/\log f_i(n)$ is increasing.
\item[(ii)] $f_2^3=o(f_1)$.
\item[(iii)] $f_1/g_1$ is increasing.
\item[(iv)] $g_2(n)\le\gamma(n)$ for every $n$, with $\gamma$ as in
Theorem~\ref{thm:A}.
\item[(v)] $\gamma=o(g_1)$.
\end{enumerate}
In \cite[\S11.6]{KP}, Kassabov and Pak conjectured that one could
replace their condition (vi) by
\[
 \frac{\log g_1(n)}{n^2}\,
 f_1^*\!\left(\frac{n}{\log g_1(n)}\right)\longrightarrow\infty,
 \tag{vi$'$}
\]
where $f_1^*$ denotes the inverse of $x\mapsto x/\log f_1(x)$ in their
notation. The first five hypotheses suffice.

\begin{corollary}\label{cor:KP}
Under \textup{(i)--(v)} there is a finitely generated group with a
growth function $h$ satisfying
\[
\begin{array}{ll}
 h(n)<f_1(n) \text{ eventually}, & h(n)>f_2(n) \text{ infinitely often},\\
 h(n)\ge g_2(n) \text{ for all }n, & h(n)<g_1(n) \text{ infinitely often}.
\end{array}
\]
\end{corollary}
\begin{proof}
Set $F=f_1$ and $q=g_1/\gamma$. By (iii), $f_1/g_1$ is bounded below
by a positive constant. Thus (v) gives $F/\gamma\to\infty$ and
$q\to\infty$, and (i) gives $\log F(n)=o(n)$. Since $f_2\ge1$, (ii)
implies $f_2=o(F)$. Apply Theorem~\ref{thm:A} and use (iv). The same
argument works with (ii) replaced by the eventual inequality $f_2<F/2$.
\end{proof}

The base groups here are the standard Grigorchuk groups. Conjecture~10.2
of \cite{KP} concerns arbitrary groups of intermediate growth.
For a related construction, Zheng \cite[Theorem~1.4]{Zheng} prescribes
the logarithm of the ball volume up to multiplicative constants in
FC-central extensions of a permutational wreath product.

\section{Pointwise oscillations}\label{sec:osc}

A marking is an ordered generating tuple. Its entries may coincide or
be trivial after passing to a quotient. For groups marked by tuples of
the same length, their \emph{diagonal product} is the subgroup of the
direct product generated by the tuples of corresponding generators.
We write $\Diag(D,U)$ for two factors. A marked epimorphism maps each
ball onto the ball of the same radius.

Say that two markings \emph{agree through radius $N$} if they give the
same equality relation on words of length at most $N$. Equivalently,
the same words of length at most $2N$ represent the identity. Indeed,
one can write each such word as $u^{-1}v$ with $|u|,|v|\le N$.

\begin{lemma}\label{lem:approx}
For every positive integer $N$ and every positive function $F$ with
$\log F(n)=o(n)$, there is a finite $2$-group $P$ with a marking by
four generators that agrees with the marking of $\Gm$ through radius
$N$ and satisfies $\gamma_P(R)>F(R)$ for some $R>N$.
\end{lemma}

\begin{proof}
We use the wreath recursion of \cite[\S5]{KP}. The generator $a$
interchanges the two subtrees of the rooted binary tree and has
trivial sections. The other generators fix the first level and satisfy
\[
 s=(a^{\epsilon_s},s),\qquad s\in\{b,c,d\},
\]
where the letters on the right belong to the next tail group.
The current letter of $\omega$ determines which permutation of
$(1,1,0)$ occurs as $(\epsilon_b,\epsilon_c,\epsilon_d)$.
With a marked group $H$ at depth $m$, let $P_m(H)$ denote the group
obtained by applying the first $m$ recursions from the bottom up.
At each step we take the subgroup of $(H'\times H')\rtimes C_2$
generated by these four elements, with $H'$ the group one level below.

Suppose that the four generators of $H$ are nontrivial involutions
and $bcd=1$. These properties persist at each step. They hold in
every tail group of $\Gm$ as well. Indeed, $\omega$ is not eventually
constant \cite[Remark~5.8]{KP}, so every tail contains a level with
$\epsilon_s=1$ for each fixed $s$.

Using $a^2=1$ and the Klein four relations on $\{1,b,c,d\}$, reduce
a word of length $\ell$ to one alternating between $a$ and a letter
from $\{b,c,d\}$. Each first-level section then has a representative
of length at most $\lceil\ell/2\rceil$. The same formal reductions
and recursions apply in $P_m(H)$ and $\Gm$ down to depth $m$.
A nontrivial local permutation above depth $m$ detects nontriviality
in both groups. If all those permutations are trivial, testing a word
of length at most $2^m$ reduces to testing words of length at most
one at the leaves. The generators there are nontrivial in both groups.
Thus $2^m\ge 2N$ suffices for agreement through radius $N$,
as in \cite[Lemma~5.11]{KP}.

Fix such an $m$ and choose an integer $r$ with
\[
 R=3^{m+1}r>N,\qquad 2^r>F(R).
\]
This is possible since $m$ is fixed. Take a power of two
$Q>\max\{4,r\}$. On $\Z/Q\Z$ the reflections $a(x)=1-x$ and
$b(x)=-x$ generate a dihedral group of order $2Q$, with $ab$ the
translation by one. In $C_2^{\Z/Q\Z}\rtimes\langle a,b\rangle$
let $c$ switch the lamp at zero and put $d=bc$. Since $b$ fixes
zero, it commutes with $c$. These four elements generate a finite
$2$-group $H$ satisfying the required relations. The words
\[
 c^{e_1}ab\,c^{e_2}ab\cdots c^{e_r}ab,\qquad e_i\in\{0,1\},
\]
record $r$ independent choices at $r$ distinct lamp positions. Hence
$\gamma_H(3r)\ge 2^r$.

Each of $b,c,d$ below a recursion step is the right section of the
corresponding generator above. For $\epsilon_{s_0}=1$, the word
$as_0a$ has right section $a$. All these lifts fix the first level,
so the right section map on their subgroup is a homomorphism.
Each step thus lifts words at a cost of at most three in length,
and distinct sections yield distinct elements. Consequently the
finite $2$-group $P=P_m(H)$ satisfies
\[
 \gamma_P(R)\ge\gamma_H(3r)\ge 2^r>F(R).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:series}
Let $D$ admit a marked epimorphism onto $\Gm$, and let $P$ be as in
Lemma~\ref{lem:approx}. There is a chain
$P=P_0\supset P_1\supset\cdots\supset P_\ell=1$ of subgroups normal
in $P$, each of index two in its predecessor, such that the groups
$D_j=\Diag(D,P/P_j)$ agree with $D$ through radius $N$ and satisfy
\begin{equation}\label{eq:double}
 \gamma_{D_{j-1}}(n)\le\gamma_{D_j}(n)\le2\gamma_{D_{j-1}}(n)
 \qquad (1\le j\le\ell,\ n\ge1).
\end{equation}
Moreover, $D_0\simeq D$ and $D_\ell$ maps onto $P$.
\end{lemma}

\begin{proof}
A nontrivial finite $2$-group has a central subgroup of order two.
Induction on the quotient and pullback give the chain. The kernel of
$D_j\to D_{j-1}$ embeds in $P_{j-1}/P_j$. Counting the fibres over
each ball proves \eqref{eq:double}. If a word of length at most $2N$
vanishes in $D$, it vanishes in $\Gm$, hence in $P$ and in every
$P/P_j$. Conversely, project to $D$. The assertions at the endpoints
follow from the definition of the diagonal product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Choose $N_0$ such that $\gamma(n)<F(n)$ for $n\ge N_0$. Start with
$D^{(0)}=\Gm$. At stage $i$, the group $D=D^{(i-1)}$ is a diagonal
product of $\Gm$ with finitely many finite groups. The product of their
orders gives a constant $C_D$ such that $\gamma_D\le C_D\gamma$.
Inductively assume $\gamma_D(n)<F(n)$ for all $n\ge N_0$.

Choose $N_i$ larger than $N_0$ and all previously selected radii, with
\[
 \gamma_D(N_i)<q(N_i)\gamma(N_i),\qquad
 \gamma_D(n)<F(n)/2\quad(n\ge N_i).
\]
Apply Lemmas~\ref{lem:approx} and~\ref{lem:series} with $N=N_i$.
Take the least $j$ for which some $R_i>N_i$ satisfies
$\gamma_{D_j}(R_i)\ge F(R_i)/2$. Such a $j$ exists since $D_\ell$
maps onto $P$, and $j>0$. Minimality applies simultaneously at
every radius $n>N_i$, so
\[
 \gamma_{D_j}(n)\le 2\gamma_{D_{j-1}}(n)<F(n)\qquad(n>N_i).
\]
The balls through radius $N_i$ keep their cardinalities. Set
$D^{(i)}=D_j$.

Let $\Gamma$ be the diagonal product of $\Gm$ and all the finite
quotients chosen in this induction. For fixed $n$, every stage from
the first with $N_i\ge n$ preserves the equality relation on words
of length at most $n$. Two words are equal in $\Gamma$ exactly when
they are equal in every finite stage. Thus $h=\gamma_\Gamma$ satisfies $h<F$ for $n\ge N_0$
and the inequalities at $N_i$ and $R_i$ persist in $\Gamma$.
Projection onto $\Gm$ gives $h\ge\gamma$ everywhere.
\end{proof}

The finite level quotients of $\Gm$ are $2$-groups and separate its
elements. Thus $\Gamma$ is residually $2$. Every element of
$\ker(\Gamma\to\Gm)$ has finite support, since a word trivial in
$\Gm$ vanishes in all sufficiently late factors. Any finite subset
of the kernel lies in a finite product, and conjugation preserves
the support. Hence the kernel is locally finite and lies in the
FC-centre of $\Gamma$, the subgroup of elements with finite
conjugacy class. If $\Gm$ is a torsion $2$-group, so is $\Gamma$.

\section{A sharp upper limit for the first Grigorchuk group}

In this section $G=G_{(012)^\infty}$ and $\gamma=\gamma_G$.

\begin{plusThm}\label{thm:plus}
In addition to the hypotheses of Theorem~\ref{thm:A}, assume that
\[
 \frac{\log F(n)}{n^{\alpha_0}}\longrightarrow\infty,\qquad
 \frac{F(n+1)}{F(n)}\longrightarrow1.
\]
Then a finitely generated residually finite torsion group can be
chosen so that its growth function $h$ satisfies all the conclusions
of Theorem~\ref{thm:A} and
\[
 \limsup_{n\to\infty}\frac{h(n)}{F(n)}=1,\qquad
 \liminf_{n\to\infty}\frac{h(n)}{F(n)}=0.
\]
\end{plusThm}

\subsection{A uniform growth bound}
Cyclically relabelling the tail generators gives the recursion
\[
 b=(a,c),\qquad c=(a,d),\qquad d=(1,b).
\]
Let the reflections $s,t$ generate a dihedral group in which $st$ has order
$e\in\{3,4,\ldots\}\cup\{\infty\}$. In its direct product with
$C_2=\langle z\rangle$ take the marking
\[
 a=s,\qquad b=t,\qquad c=tz,\qquad d=z.
\]
Write $E_{m,e}$ for the group obtained by placing $m$ levels of this
recursion above the marked direct product. The short word argument of
Lemma~\ref{lem:approx} applies after the cyclic relabelling, so
$E_{m,e}$ and $G$ agree through radius $N$ when $2^m\ge2N$.

We claim that an absolute constant $C$ satisfies
\begin{equation}\label{eq:uniform}
 \log\gamma_{E_{m,e}}(n)\le C n^{\alpha_0},\qquad
 \log\gamma_G(n)\le C n^{\alpha_0}\qquad(n\ge1).
\end{equation}
Following Bartholdi \cite[\S4]{Bartholdi}, give $a,b,c,d$ the
respective weights
\[
 1-\eta^3,\qquad\eta^3,\qquad 1-\eta^2,\qquad 1-\eta.
\]
The last three satisfy the triangle inequalities, so reduction to an
alternating word does not increase its weight. For $s'=b,c,d$ the two
sections of $as'$ or $s'a$ have total weight $\eta,\eta^2,\eta^3$,
respectively, in each case $\eta$ times the weight of the pair.
Pair consecutive letters in every reduced section word, leaving at
most one letter unpaired per word. For the sum $S_j$ of the weights
at depth $j$ this gives
\[
 S_{j+1}\le\eta S_j+C_0 2^j\qquad(j<m).
\]
All weights are positive. Iteration bounds the total unweighted
length at depth $j\le m$ by $O(\eta^j n+2^j)$. Above that depth
there are at most $2^{2^j-1}$ choices of local permutations.

Put $b_0=2/\eta$. If $n\le b_0^m$, take
$j=\lfloor\log_{b_0}n\rfloor$. Then $\eta^j n\le b_0 2^j$.
Recording the section words with separators takes $O(2^j)$ symbols.
Together with the local permutations they determine the element, and
$2^j\le n^{\alpha_0}$. This also proves the bound for $G$, for which
the depth is unrestricted.

If $n>b_0^m$, take $j=m$ and put $d_0=2^m$. A ball of radius $\ell$
in the bottom group has size at most $C_1(\ell+1)$ uniformly in $e$,
since a reduced dihedral word alternates between $s$ and $t$ and the
$z$-coordinate has two choices. For an integral bound
$L=O(\eta^m n+d_0)$ on total length there are at most
$\binom{L+d_0}{d_0}$ length vectors. By the arithmetic-geometric
mean inequality, each gives at most $[C_1(1+L/d_0)]^{d_0}$ tuples.
Using $\binom{L+d_0}{d_0}\le[\exp(1)(1+L/d_0)]^{d_0}$ and including
the local permutations, we get
\[
 \log\gamma_{E_{m,e}}(n)
 =O\!\left(2^m\log(2+n/b_0^m)\right)=O(n^{\alpha_0}).
\]
Here $b_0^{\alpha_0}=2$ and $\log(2+x)=O(x^{\alpha_0})$ for $x\ge1$.

\subsection{The order of the kernel}

\begin{lemma}\label{lem:kernel}
Let $D$ be a diagonal product of $G$ with finitely many finite groups.
For each fixed $m$ there are integers $d,J\ge1$ such that for every
integer $e\ge3$ coprime to $J$ the projection
$\Diag(D,E_{m,e})\to D$ has kernel of order $e^d$.
\end{lemma}

\begin{proof}
First take $e=\infty$. The quotient of the bottom group by the
rotation subgroup $\langle st\rangle$ is a marked quotient of $G$
isomorphic to $C_2^2$. Indeed, let $\chi_j$ be the sum modulo two
of the local permutations at depth $j$, starting with the root at
depth zero. These are homomorphisms since $G$ permutes each level.
The character $\chi_0$ detects only $a$. The next three vanish on
$a$ and have values $(1,1,0),(1,0,1),(0,1,1)$ on $(b,c,d)$.
Thus $(\chi_0+\chi_1,\chi_3)$ sends $a,b,c,d$ to
$(1,0),(1,0),(1,1),(0,1)$, the images of $s,t,tz,z$ in the quotient.

A marked epimorphism at the bottom induces a marked epimorphism at
each recursion step. Starting with $G$ recovers $G$ at the top.
Consequently, reducing all leaf coordinates of $E_{m,\infty}$ modulo
rotations gives a marked quotient of $G$. Since $D$ maps onto $G$,
the images in $E_{m,\infty}$ of words trivial in $D$ form a subgroup
\[
 W\le\langle st\rangle^{2^m}\simeq\Z^{2^m}.
\]
In particular these images have trivial permutation part.

If $W=1$, then $E_{m,\infty}$ is a quotient of $D$. The first
Grigorchuk group is torsion \cite[Theorem~2.1]{Grigorchuk}, hence
so is $D$. But the right section maps on first-level stabilizers are
onto, as in Lemma~\ref{lem:approx}, with $b,c,d$ permuted. Successive
lifts of $st$ therefore have infinite order. This proves
$d=\operatorname{rank} W\ge1$.

For finite $e$ the map $E_{m,\infty}\to E_{m,e}$ reduces each
rotation coordinate modulo $e$. The kernel in the statement,
identified with its projection to the second factor, is precisely the
image of $W$ under this reduction. Let $J$ be the product of the
nonzero invariant factors of the inclusion $W\hookrightarrow\Z^{2^m}$.
Smith normal form gives image size $e^d$ when $\gcd(e,J)=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plus}]
Set $\widetilde q=\min\{q,\sqrt{F/\gamma}\}$.
Since $\widetilde q\to\infty$, we may use it in place of $q$ in the
induction of Theorem~\ref{thm:A}.
Fix the current group $D$ and $0<\eps<1/4$. Choose $N$ beyond $N_0$
and all previously selected radii, so that
$\gamma_D(N)<\widetilde q(N)\gamma(N)$ and, for all $m,e$,
\[
 \gamma_{\Diag(D,E_{m,e})}(n)
 \le\gamma_D(n)\gamma_{E_{m,e}}(n)<F(n)\qquad(n>N).
\]
Indeed, by \eqref{eq:uniform} the logarithm of the product is at most
$\log C_D+2Cn^{\alpha_0}=o(\log F(n))$. Fix $m$ with $2^m\ge2N$.
Then $\Diag(D,E_{m,e})$ agrees with $D$ through radius $N$.

Take $d,J$ from Lemma~\ref{lem:kernel}. For some sufficiently large
$A>1$ a finite set of integers $e\ge3$ congruent to $1$ modulo $J$
has the following property. For every $x\in[A,2A]$, one of them satisfies
\[
 (1-\eps)x<e^d<x.
\]
In fact, take the largest such power strictly less than $x$ and use
$(e+J)^d/e^d\to1$. Choose a representing word for each element of
each kernel $\ker(\Diag(D,E_{m,e})\to D)$ in this finite collection,
and let $C_*$ be the largest of their lengths.

Choose $N'>N+C_*$ such that for $n\ge N'$,
\[
 \gamma_D(n)<F(n)/(2A),\qquad F(n+C_*)<(1+\eps)F(n).
\]
The second estimate follows by multiplying $C_*$ successive ratios.
Apply Lemmas~\ref{lem:approx} and~\ref{lem:series} with $N',F$.
Take the least $j$ for which $\gamma_{D_j}(n)\ge F(n)/(2A)$ somewhere
beyond $N'$, and put $U=P/P_j$, $D'=\Diag(D,U)$. By \eqref{eq:double},
\[
 L=\max_{n>N'}\frac{\gamma_{D'}(n)}{F(n)}
 \in[1/(2A),1/A).
\]
The maximum is attained at some $R>N'$ since $D'$ has only finitely
many finite factors besides $G$, whence this ratio tends to zero.

Choose $e$ for $x=1/L$, and put $D''=\Diag(D',E_{m,e})$.
Inside $E_{m,e}$ the kernel over $D'$ is contained in the kernel
over $D$. Conversely, each chosen word for the latter kernel is
trivial in $D$ and hence in $G$. Its length is at most $C_*<N'$,
so it is trivial in $P$ and in $U$. Thus the two kernels coincide
and have order $e^d$.

Through radius $N'$, the group $D''$ agrees with $\Diag(D,E_{m,e})$.
It therefore retains the inequality at $N$ and the strict upper bound
on $[N_0,N']$. For $n>N'$ we have
$\gamma_{D''}(n)\le e^d L F(n)<F(n)$. Lift each element of
$B_{D'}(R)$ by a word of length at most $R$ and multiply the lift
by every kernel element. Distinct lifts lie in distinct fibres, so
\[
 \frac{\gamma_{D''}(R+C_*)}{F(R+C_*)}
 \ge\frac{e^d\gamma_{D'}(R)}{F(R+C_*)}
 >\frac{1-\eps}{1+\eps}.
\]

Repeat with $\eps\to0$, choosing the next $N$ larger than $R+C_*$.
In the resulting diagonal product the ratios at the successive
radii $N$ are less than $\sqrt{\gamma(N)/F(N)}\to0$, while those
at $R+C_*$ tend to one. Projection to $G$ gives the lower bound.
All new factors are finite and their short relations eventually include
every fixed relation of $G$. As in Section~\ref{sec:osc}, this gives
residual finiteness and a locally finite kernel over the torsion
group $G$. The dihedral factors here may have elements of odd order.
\end{proof}

\section{Prescribing the growth exponents}\label{sec:profile}

\begin{theorem}\label{thm:profile}
Let $\psi\colon[0,\infty)\to[0,\infty)$ satisfy $\psi(0)=0$ and
\[
 \tfrac34(t-s)\le\psi(t)-\psi(s)\le t-s
 \qquad(0\le s<t).
\]
There is a finitely generated, residually finite group $\Lambda$ of
intermediate growth such that
\begin{equation}\label{eq:profile}
 \log\log\gamma_\Lambda(n)=\psi(\log n)+o(\log n).
\end{equation}
In particular, the group has subexponential growth even for $\psi(t)=t$.
\end{theorem}

For comparison, Bartholdi and Erschler \cite[Theorem~A]{BE} realize
increasing unbounded functions $f$ up to growth equivalence when
$f(2R)\le f(R)^2\le f((2/\eta)R)$ for large $R$.
For $\psi(t)=3t/4$, the precision in \eqref{eq:profile} is
$\log\gamma_\Lambda(n)=n^{3/4+o(1)}$, allowing a factor $n^{o(1)}$
in the logarithm of the volume.

\begin{proof}[Deduction of Theorem~\ref{thm:B}]
For $a=b=\beta$ take $\psi(t)=\beta t$. If $a<b$, set $t_0=0$
and $t_j=2^{2^j}$ for $j\ge1$. Starting at the origin, take a
continuous piecewise linear function with slopes alternating between
$a$ and $b$ on successive intervals $[t_{j-1},t_j]$. For $t>0$ we have
$\psi(t)/t\in[a,b]$. Since $t_{j-1}/t_j\to0$, the difference between
$\psi(t_j)/t_j$ and the slope on the last interval tends to zero.
Use \eqref{eq:profile} at $n_j=\lfloor\exp(t_j)\rfloor$, for which
$\log n_j=t_j+o(1)$.
\end{proof}

\section{Traverses in finite Schreier graphs}\label{sec:graphs}

We recall the random graphs of \cite[\S4]{BIKMNZ} and give the
estimates from Propositions~4.1--4.3 there in the form we need.
Let $I$ be a finite labelled graph with left and right endpoints.
The letters $a,b,c,d$ act along edges as involutions, possibly
partially defined. For a word $w=s_1\cdots s_n$, a forward
\emph{traverse} is an interval $[i,j]$ of letter positions such that
the path from the left endpoint reading $s_i,\ldots,s_j$ ends at
the right endpoint and visits neither endpoint in its interior
\cite[Definition~2.1]{BIKMNZ}. Its duration is $j-i+1$.
Let $T_I(w)$ count such intervals. Here and below $|w|$ counts the
letters as written, before any reduction.

\subsection{The random graphs}
Fix an integer $r\ge6$. Start with a single $a$-edge $I_0$.
Given $I_j$, take two copies of this same graph. Identify their
right endpoints with the initial vertices $v_1$ of two chains
indexed by $0,1$. The two old left endpoints become the endpoints
of $I_{j+1}$. Each chain has $2r-1$ vertices
\[
 v_1,u_1,v_2,u_2,\ldots,v_{r-1},u_{r-1},v_r.
\]
Put $u_r=v_r$. The letter $b$ exchanges $v_i,u_i$, fixing $v_r$,
and $a$ exchanges $u_i,v_{i+1}$ for $i<r$. Only $a$ is defined at
the two outer endpoints.

Independently of earlier choices take a uniform
$\xi\in\FF_2^r\setminus\{0\}$. At $v_i,u_i$ let $d$ add $\xi_i$
to the chain index modulo two, keeping the position fixed, and set
$c=bd$ on the chains. These letters satisfy the Klein four relations.
The graph is connected since $\xi\ne0$. Its size satisfies
$s_0=2$, $s_{j+1}=2s_j+4r-4$, so
\[
 s_j=|I_j|=2^{j+1}+(2^j-1)(4r-4).
\]

Condition on $I_j$. Replace the two chain indices by the elements
$\zeta\in\FF_2^r$, attach a copy of $I_j$ to each chain, and let
$d$ add the basis vector $e_i$ at position $i$. Projection by
$\zeta\mapsto\langle\xi,\zeta\rangle$ gives $I_{j+1}$, with the copy
indexed by zero on the left. For each possible starting time, follow
the path in this larger graph from the outer endpoint of copy zero
until the next visit to an outer endpoint of any copy. Discard paths
that do not reach such an endpoint or have exit index $\zeta=0$.

Before a path can change chains it must traverse copy zero of $I_j$.
Thus there are at most $T_{I_j}(w)$ candidate starting times.
The stopping time and exit index in the larger graph are independent
of $\xi$. The projection gives a forward traverse precisely when
$\langle\xi,\zeta\rangle=1$, with probability $2^{r-1}/(2^r-1)$
for each nonzero $\zeta$. Put $k=2^{r-2}$ and $\delta=2^{1-k}$.
Iterating the conditional estimate from $T_{I_0}(w)\le|w|$ gives
\[
 \E T_{I_k}(w)
 \le\left(\frac{2^{r-1}}{2^r-1}\right)^k|w|\le\delta |w|,
\]
since $(1-2^{-r})^k\ge1-k2^{-r}=3/4$.

\subsection{One sample for all words}
Let $s=|I_k|$, $M=3s$ and $N=2M/\delta$. Draw $N$ independent graphs
$I^{(1)},\ldots,I^{(N)}$. For a fixed word of length $n>0$, set
$Y_i=\min\{M,T_{I^{(i)}}(w)\}/M$. Then $\E Y_i\le\delta n/M$.
Using $2^y\le1+y\le2^{2y}$ for $0\le y\le1$, independence and
Markov's inequality give
\[
 \Pr\!\left\{\frac1N\sum_i MY_i>4\delta n\right\}
 \le 2^{-4N\delta n/M}\prod_i\E 2^{Y_i}
 \le 2^{-2N\delta n/M}=2^{-4n}.
\]
Since $\sum_{n\ge1}4^n2^{-4n}=1/3$, we may fix a sample for which
the truncated average is at most $4\delta|w|$ for every word.

On each graph the sum of the durations of all traverses is at most
$sn$ \cite[Lemma~2.2]{BIKMNZ}. Indeed, at the beginning of each step
the traverses in progress occupy distinct vertices. If two met,
reversing the partial permutations up to the later starting time
would give an interior visit to the left endpoint by the earlier
path. A fixed starting time determines at most one traverse.
Thus there are at most $sn/2^{3k}\le\delta n$ traverses of duration
at least $2^{3k}$, since $r-1\le k\le2^{k-1}$ gives $s\le2^{2k+1}$.

For $0\le\ell<3k$, split $w$ into blocks of length $2^\ell$, allowing
a shorter last block. Traverses starting in a given block with duration
in $[2^\ell,2^{\ell+1})$ lie in the subword $v$ made of that block
and the next two, when present. Their number is at most
$s|v|/2^\ell\le M$ and at most $T_I(v)$. Apply the truncated estimate
to each $v$ and sum over starting blocks. Each position occurs at
most three times, giving an average at most $12\delta n$ at this
scale. Summing over the $3k$ scales and adding the long traverses gives
\begin{equation}\label{eq:traverses}
 \frac1N\sum_{i=1}^NT_{I^{(i)}}(w)\le(36k+1)\delta|w|.
\end{equation}

\subsection{Joining the graphs}
Join consecutive samples by letting $b,c$ exchange the right endpoint
of one and the left endpoint of the next, with $d$ fixing both.
Complete $b,c,d$ by loops at the two outer endpoints. This gives a
connected Schreier graph $X$. A forward traverse of $X$ contains a
forward traverse of each sample. Take the first visit to that sample's
right endpoint and the last visit to its left endpoint before it.
Different traverses of $X$ give distinct intervals in each sample,
since the position and time determine by reversal the most recent
departure from the left endpoint of $X$. Hence $T_X(w)$ is bounded
by the left side of \eqref{eq:traverses}. Applying this to the inverse
word bounds the reverse traverses. We also have
\[
 |X|=Ns=6s^2/\delta,\qquad \log_2|X|=3k+O(\log r).
\]

\section{Alternation and permutational wreath products}\label{sec:wreath}

\subsection{Two choices of vertices}
Use right actions from now on. On $Y=X\times\{1,\ldots,5\}$ let
$Q$ be generated by six permutations, with the corresponding symmetric
word metric. Two fixed generators of $\Alt(5)$ act on the second
coordinate. The other four, denoted by $s_{12}$ for
$s\in\{a,b,c,d\}$, act as $s$ on copies $1,2$ of $X$ and fix the
other copies pointwise. Write $D=|Y|$.

Conjugation gives all $s_{ij}$ for $i\ne j$. Connectivity of $X$
then implies that $Q$ is transitive. Each generator is a product of
a bounded number of commutators whose entries have bounded word
length, with absolute bounds. This follows for the first two from
the perfectness of the fixed finite group $\Alt(5)$. For the others
take $\pi=(1\,2)(4\,5)$ and observe that
\[
 [s_{13},\pi]=s_{13}s_{23}=s_{12},\qquad [u,v]=uvu^{-1}v^{-1}.
\]

Fix distinct $L,R\in Y$. For each starting point $y$ follow the
trajectory of a word $w$ in the generators of $Q$ and their inverses,
including time zero. Keep only the visits to $L,R$ and count the
changes between successive entries. Let $T(w)$ be the sum over all
starting points and put
\[
 \lambda=\sup_{|w|>0}\frac{T(w)}{|w|}.
\]
Each prefix acts by a permutation, so at each step there are at most
two arrivals at the distinguished points. A simple path from $L$ to
$R$ contributes at least one change. Hence $1/D\le\lambda\le2$.

First take the two outer endpoints in copy one of $X$ and denote
the rate by $\lambda^-$. For each fixed initial second coordinate,
its evolution is independent of the first coordinate. The projections
onto $X$ thus follow one common word $v$ of length at most $|w|$
after deleting idle steps. Counting all endpoint visits regardless
of the second coordinate can only increase the number of changes,
and idle steps contribute no changes. Summed over all initial
vertices of $X$, the projected count is $T_X(v)+T_X(v^{-1})$.
Indeed, each change gives a traverse in one direction, and the
starting time and vertex of a traverse determine the initial vertex
uniquely by reversing the prefix. Sum over the five initial second
coordinates and use \eqref{eq:traverses} to obtain
\begin{equation}\label{eq:slow}
 \lambda^-\le10(36k+1)\delta\le D^{-1/3+o(1)}
 \qquad(r\to\infty).
\end{equation}
Here $\log_2 D=3k+O(\log r)$. For the second choice take two adjacent
vertices in copy one exchanged by some $s_{12}$. That single letter
contributes two changes, so $\lambda^+=2$. Both choices use the
same action of $Q$ on $Y$.

\subsection{Word length in the base group}
Put $K=21$ and $P=\Alt(K)$. Let $V$ be generated by the images $A,B$
of two specified homomorphisms $P\to V$, possibly trivial. Use
$A\cup B$ as generating set. Form the permutational wreath product
\[
 W(V)=V^Y\rtimes Q,\qquad
 (v,q)(v',q')=\big((v_yv'_{yq})_{y\in Y},qq'\big).
\]
Take the six generators of $Q$ as moves. The switches are all elements
of $A$ supported at $L$ and all elements of $B$ supported at $R$.
Transitivity lets us conjugate the two subgroups to any coordinate,
so the moves and switches generate $W(V)$.

\begin{lemma}\label{lem:write}
For $|(v,q)|_{W(V)}\le n$ we have
\begin{equation}\label{eq:sum}
 \sum_{y\in Y}|v_y|_V\le\lambda n+D.
\end{equation}
There is an integer $t_0\ge1$ depending only on the marked permutation
action and the two points such that, for every integer $t\ge t_0$,
\begin{equation}\label{eq:write}
 |((v_y)_y,1)|_{W(V)}\le 7Dt/\lambda
 \quad\text{whenever } |v_y|_V\le t\text{ for all }y.
\end{equation}
\end{lemma}

\begin{proof}
The multiplication law assigns a switch to coordinate $y$ precisely
when the trajectory from $y$ is at the switch vertex. Omitting unused
visits cannot increase the number of changes. Consecutive switches of
the same type along a trajectory combine into a single letter.
Thus the length in each coordinate is at most one plus the number
of changes on that trajectory. Applying the definition of $\lambda$
to the subword of moves gives \eqref{eq:sum}.

Conversely, choose a nonempty move word $u$ with $T(u)\ge\lambda|u|/2$
and a representative $w_q$ for every $q\in Q$. Concatenate, in any
fixed order, the words
\[
 w_q(uu^{-1})^\ell w_q^{-1}\quad(q\in Q),\qquad
 \ell=\left\lceil\frac{(t+1)D}{2|Q|T(u)}\right\rceil .
\]
Each word acts trivially. The number of changes along a concatenated
path is at least the sum for its pieces, since a repeated entry at
a joint contributes no change. The return path reverses the record
of visits. For each $y$, every point occurs as $yq$ exactly $|Q|/D$
times. Thus the trajectory from each $y$ makes at least
$2\ell |Q|T(u)/D\ge t+1$ changes.

Represent each $v_y$ by an alternating word in $A,B$ of length at
most $t$. Merge consecutive equal visits in each record. Skipping
at most the first entry gives the prescribed sequence of switch types.
At any time exactly one starting point maps to $L$ and a different
one to $R$. The two possible switches commute and do not move any
point, so we can carry out all prescriptions simultaneously with
at most $Dt$ switches. The move length is at most
\[
 2\sum_{q\in Q}|w_q|+2|Q||u|+(t+1)D|u|/T(u).
\]
For $t\ge t_0$ large enough the first two terms together are at most
$Dt/\lambda$. The last is at most $4Dt/\lambda$, and
$Dt\le2Dt/\lambda$, proving \eqref{eq:write}.
\end{proof}

\subsection{Two alternating subgroups}
To iterate the construction we embed $W(V)$ in a group generated by
two images of the same $P$. Take the generators
$(1\,2\,\cdots\,21)$ and $(1\,2\,3)$ of $P$. Conjugating the latter
by powers of the former gives all adjacent three-cycles, which generate
$P$. Use their two images in each of $A,B$ as four switches. Together
with the six moves they give ten generators $s_1,\ldots,s_{10}$ of
$W(V)$. Since $P$ is fixed, the corresponding symmetric word length
and the previous length differ by at most an absolute factor.

Let $P$ permute $K$ coordinates in its natural action. Put
\[
 U(V)=W(V)^K\rtimes P,\qquad
 z=(s_1,\ldots,s_{10},1,\ldots,1)\in W(V)^K.
\]
Use the two homomorphisms $P\to U(V)$ given by
$\pi\mapsto\pi$ and $\pi\mapsto z\pi z^{-1}$.

\begin{lemma}\label{lem:mark}
The two images generate $U(V)$. For the word metric from their union,
every single-coordinate embedding $W(V)\hookrightarrow U(V)$ is
Lipschitz with an absolute constant. Conversely, the sum of the
lengths of the $K$ coordinates in $W(V)$ of an element of length
at most $n$ in $U(V)$ is at most $20n$.
\end{lemma}

\begin{proof}
For $j\le10$ choose a three-cycle $\pi$ supported on $j$ and two
positions greater than ten. Then $z\pi z^{-1}\pi^{-1}$ has entries
$s_j,s_j^{-1}$ at two positions and is trivial elsewhere. By double
transitivity, conjugating by $P$ puts this ordered pair at any two
distinct positions. Thus at cost at most $4|u|$ we can write any
word $u$ in the ten generators and their inverses at a given coordinate,
leaving a possible extra entry at one chosen auxiliary coordinate.

Write a second word $v$ at the same coordinate using a different
auxiliary coordinate. The commutator of the resulting elements is
supported at the chosen coordinate and equals $[u,v]$ there.
Each move is a bounded product of commutators of bounded length by
the calculation above. The same holds for the switches, since they
are images of elements of the fixed finite perfect group $P$.
We can therefore realize each $s_j$ alone at any position at uniformly
bounded cost. This proves generation and the Lipschitz bound.

Conversely, expanding $z\pi z^{-1}$ gives at most twenty letters
$s_j^{\pm1}$ in total. Permuting coordinates preserves total length,
giving the bound $20n$.
\end{proof}

\section{Iterating the finite wreath products}\label{sec:iteration}

\subsection{One level and the marked limit}
Lemmas~\ref{lem:write} and~\ref{lem:mark} give an absolute integer
$C\ge2$ with the following two properties. An element of $U(V)$
is specified by a permutation in $P$, $K$ permutations in $Q$ and
$KD$ elements of $V$. There are at most $K!(D!)^K$ choices of the
permutations. For an element of length at most $n$, the total length
of the $V$-coordinates is bounded by
\begin{equation}\label{eq:oneup}
 20\lambda n+KD\le C\lambda n+CD.
\end{equation}
In the first copy of $W(V)$ we can prescribe all $D$ entries of $V$
independently, each of length at most an integer $t\ge t_0$, with
every permutation and all other coordinates trivial, at cost at most
\begin{equation}\label{eq:onedown}
 CDt/\lambda.
\end{equation}
Different $D$-tuples give distinct elements.

Choose a parameter and a pair of vertices at each level. Denote the
construction there by $U_i$ and its data by $D_i,\lambda_i,t_{0,i}$.
Starting with the trivial group with two trivial maps from $P$, form
the finite marked groups
\[
 \Lambda_j=U_1\big(U_2(\cdots U_j(1)\cdots)\big).
\]
An epimorphism $V\to V'$ compatible with both maps from $P$ induces
an epimorphism $W(V)\to W(V')$ by applying it in every coordinate.
It sends the tuple $z$ for $V$ to that for $V'$, and hence induces a
marked epimorphism $U(V)\to U(V')$. Starting with $U_{j+1}(1)\to1$
we get marked epimorphisms $\Lambda_{j+1}\to\Lambda_j$.

Take $\Lambda$ to be the diagonal product of all $\Lambda_j$ with the
marking indexed by two copies of $P$. It is finitely generated and
residually finite. For each fixed radius there are finitely many
pairs of words to test. Once two words differ in $\Lambda_j$, they
differ at every deeper stage. Thus the equality relation stabilizes
and agrees with that in $\Lambda$. Every finite stage gives a lower
bound for the limiting ball, and an upper bound uniform over all
sufficiently deep stages passes to the limit.

\subsection{Volume bounds}
Write
\[
 M_m=\prod_{i=1}^m D_i,\quad L_m=\prod_{i=1}^m(D_i/\lambda_i),
 \quad x_m=\log M_m,\quad y_m=\log L_m,
\]
with $M_0=L_0=1$. We have $D_i>4$ and $\lambda_i\le2$, so $L_m$
is strictly increasing. In what follows the $C_j$ are absolute
constants.

For $n\le L_m$ and $j\ge m$, expand an element of length at most $n$
in $\Lambda_j$ through $m$ levels. After level $i$ there are $K^i M_i$
remaining coordinates. Write $s_i$ for their total length, with
$s_0\le n$. Applying \eqref{eq:oneup} to the $K^{i-1}M_{i-1}$
preceding coordinates gives
\[
 s_i\le C\lambda_i s_{i-1}+CK^{i-1}M_i.
\]
Divide by $M_i$ and iterate. Since $\lambda_i/D_i\le1$,
\[
 \frac{s_m}{M_m}\le C^m\frac{n}{L_m}
 +\sum_{i=1}^m C^{m-i+1}K^{i-1}\le C_1^m.
\]
The last coordinates can be recorded by words over a fixed alphabet
with separators, using at most $s_m+K^mM_m$ symbols. The logarithm
of the number of records is at most $C_2^mM_m$. For the permutation
parts the logarithm of the number of choices is bounded by
\[
 \sum_{i=1}^m K^{i-1}M_{i-1}\log\!\left(K!(D_i!)^K\right)
 \le C_3^mM_m\left(1+\max_{i\le m}\log D_i\right).
\]
Taking the marked limit gives
\begin{equation}\label{eq:up}
 \log\gamma_\Lambda(\lfloor L_m\rfloor)
 \le C_4^mM_m\left(1+\max_{i\le m}\log D_i\right).
\end{equation}

Let $t_{0,i}^\pm$ be the two thresholds of Lemma~\ref{lem:write}
for the two choices at level $i$. Put
$T_m=1+\max_{i\le m}\{t_{0,i}^+,t_{0,i}^-\}$.
In $\Lambda_{m+1}$ retain only the first $W$-coordinate at each of
the first $m$ levels, and within it all $D_i$ base coordinates.
This leaves $M_m$ copies of $U_{m+1}(1)$. In each copy choose
independently the identity or a fixed nonidentity element of the
first copy of $P$, of length one.

Apply \eqref{eq:onedown} from level $m$ back to level one.
Start with the length bound $T_m$ and replace the current bound $t$
by $\lceil CD_i t/\lambda_i\rceil$ at level $i$. The bound stays
at least $T_m$, and rounding gives at most $2CD_i t/\lambda_i$.
The $2^{M_m}$ resulting elements are distinct. Thus
\begin{equation}\label{eq:down}
 \log\gamma_\Lambda\!\left(\left\lceil T_m(2C)^mL_m\right\rceil\right)
 \ge M_m\log 2.
\end{equation}

\subsection{Choosing the levels}

\begin{proof}[Proof of Theorem~\ref{thm:profile}]
For each sufficiently large $r$, fix the graph of Section~\ref{sec:graphs}
and both choices of vertices, with data $D(r),t_0^\pm(r)$.
Take a nondecreasing integer sequence $r_i\to\infty$ sufficiently slow
that $d_i:=\log D(r_i)=o(i)$ and $\log T_i=o(i)$. Concretely, start
at a large $r_*$ and repeat each parameter until the next can be used
while satisfying, for all sufficiently large $i$,
\[
 \max_{r_*\le r\le r_i}
 \{\log D(r),\log(2+t_0^+(r)),\log(2+t_0^-(r))\}\le\sqrt i.
\]
Each fixed finite set of parameters eventually satisfies this bound.
Thus $d_i\to\infty$, $m=o(x_m)$ and $\max_{i\le m}d_i=o(m)$.

The slope bounds make $\psi$ an increasing bijection of $[0,\infty)$
onto itself. Its inverse $\phi$ has secant slopes in $[1,4/3]$.
The possible increments $y_i-y_{i-1}$ are
\[
 a_i=\log(D_i/\lambda_i^+)\le d_i,\qquad
 b_i=\log(D_i/\lambda_i^-).
\]
By \eqref{eq:slow} and $\lambda_i^-\ge1/D_i$,
\[
 (4/3-o(1))d_i\le b_i\le 2d_i.
\]
Take $r_*$ large enough that $b_i\ge d_i+\sqrt{d_i}$ for every $i$.
Let $p_i$ be the point in $[d_i+\sqrt{d_i},b_i]$ closest to
$\phi(x_i)-\phi(x_{i-1})$. The change is at most
\[
 \sqrt{d_i}+\max\{0,4d_i/3-b_i\}=o(d_i).
\]
Since $x_m=\sum_{i\le m}d_i$, summing gives
$\sum_{i\le m}p_i=\phi(x_m)+o(x_m)$ uniformly in $\psi$.

Choose $a_i$ if $y_{i-1}-\sum_{j<i}p_j\ge0$, and $b_i$ otherwise.
As $a_i\le p_i\le b_i$, the absolute error cannot increase unless
it crosses zero, in which case it is at most $b_i-a_i$. Induction
gives
\[
 \left|y_m-\sum_{i\le m}p_i\right|
 \le2\max_{i\le m}d_i=o(m).
\]
Consequently $y_m=\phi(x_m)+o(x_m)$. The lower cutoff in the
definition of $p_i$ gives a further estimate needed for
subexponential growth, namely
\[
 \frac{y_m-x_m}{m}\ge\frac1m\sum_{i\le m}\sqrt{d_i}-o(1)
 \longrightarrow\infty.
\]

To pass from these radii to all integers, put
\[
 u_m=\log\lfloor L_m\rfloor,\qquad
 v_m=\log\left\lceil T_m(2C)^mL_m\right\rceil .
\]
Both sequences are increasing, with $u_m=y_m+o(1)$ and
$v_m=y_m+O(m)$. Since $y_m-y_{m-1}\le2d_m$, $\log T_m=o(m)$ and
$m=o(x_m)$, consecutive differences in both sequences are $o(x_m)$.
For a large integer $n$, take $m,\ell$ such that
\[
 u_{m-1}<\log n\le u_m,\qquad v_\ell\le\log n<v_{\ell+1}.
\]
We have $x_{i+1}/x_i\to1$ and $x_i\le\phi(x_i)\le4x_i/3$. Hence
$\log n=\phi(x_m)+o(x_m)=\phi(x_\ell)+o(x_\ell)$.
As $\psi$ is $1$-Lipschitz, both $x_m$ and $x_\ell$ equal
$\psi(\log n)+o(\log n)$. By monotonicity and
\eqref{eq:up}--\eqref{eq:down},
\[
 x_\ell+\log\log 2
 \le \log\log\gamma_\Lambda(n)\le x_m+O(m).
\]
This proves \eqref{eq:profile}.

Finally, \eqref{eq:up} yields
\[
 \frac{\log\gamma_\Lambda(\lfloor L_m\rfloor)}{\lfloor L_m\rfloor}
 \le\exp\!\big(x_m-y_m+O(m)\big)\longrightarrow0.
\]
The function $\log\gamma_\Lambda$ is subadditive by the ball product
inclusion, so Fekete's lemma gives
$\lim_{n\to\infty}\log\gamma_\Lambda(n)/n=0$.
Since $\psi(t)\ge3t/4$, \eqref{eq:profile} also implies growth faster
than every polynomial. Thus $\Lambda$ has intermediate growth.
\end{proof}

\section{Incomparable growth functions at a fixed exponent}

Brieussel \cite[Theorem~7.2]{Brieussel} constructed uncountable
antichains of growth types for any prescribed lower and upper exponents
$\alpha_0\le a<b\le1$. The uniformity of \eqref{eq:profile} gives
antichains also when the two exponents coincide.

\begin{corollary}\label{cor:antichain}
For every $\beta\in[3/4,1]$ there is a continuum of finitely generated,
residually finite groups of intermediate growth with pairwise
incomparable growth functions, each satisfying
$\lim_{n\to\infty}\log\log\gamma(n)/\log n=\beta$.
For any ordered pair $f,g$ of distinct functions in this family, there
are no constants $A,C\ge1$ such that $f(n)\le A g(\lceil Cn\rceil)$
for all sufficiently large $n$.
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{thm:profile} the graphs, the thresholds
for both choices of vertices and the sequence $r_i$ can be fixed
before $\psi$ is chosen. The errors in $y_m=\phi(x_m)+o(x_m)$,
the bounds for consecutive logarithmic radii and the $O(m)$ errors
in the double logarithms are uniform in $\psi$. At each fixed level,
$u_m,v_m$ have upper bounds independent of $\psi$, so the indices
$m,\ell$ used for interpolation tend to infinity uniformly with $n$.
There is therefore a function $\epsilon(t)\to0$ such that for every
$\psi$ and its corresponding group, for all sufficiently large $n$,
\[
 \big|\log\log\gamma_\Lambda(n)-\psi(\log n)\big|
 \le\epsilon(\log n)\log n.
\]

Choose $\sigma\in\{-1,1\}$ and $c>0$ so that
$\beta+\sigma c\in[3/4,1]$. Set $\delta_j=c/j$ and choose
$0=t_0<t_1<t_2<\cdots$ recursively so that
\[
 t_{j-1}+j\le\delta_j^2 t_j,\qquad
 \sup_{t\ge t_j-1}\epsilon(t)\le\delta_j^2.
\]
Given a binary sequence, form a continuous piecewise linear function
$\psi$ starting at zero, with slope $\beta$ or $\beta+\sigma\delta_j$
on $[t_{j-1},t_j]$ according as the $j$th bit is zero or one.
The slopes tend to $\beta$, so $\psi(t)/t\to\beta$. If two sequences
differ at position $j$, the earlier intervals contribute
$O(t_{j-1})$ to their difference. Thus
\[
 \psi_1(t_j)-\psi_2(t_j)=\pm\delta_jt_j+O(\delta_j^2t_j),
\]
with sign determined by the order of the two slopes on this interval.

For every infinite binary string concatenate its prefixes of lengths
$1,2,\ldots$, each immediately followed by its bitwise complement.
The sequences arising from any two distinct strings differ infinitely
often in both orders. Set $n_j=\lfloor\exp(t_j)\rfloor$. Fix $C\ge1$.
On the subsequence where the first slope is larger, uniformity and
the $1$-Lipschitz bound give
\[
 \log\log\gamma_1(n_j)-\log\log\gamma_2(\lceil Cn_j\rceil)
 =\delta_jt_j+O_C(\delta_j^2t_j+1)\longrightarrow\infty,
\]
since $\delta_j\to0$ and $\delta_j^2t_j\ge j$. A fixed multiplicative
factor on $\gamma_2$ changes its double logarithm by $o(1)$.
Interchanging the groups on the opposite subsequence proves
incomparability in both directions.
\end{proof}

\section*{Use of artificial intelligence}
GPT-6.3 Astra supplied the proofs of the main results. The authors
revised and formalized these proofs. Codex assisted with checking
the arguments and references, editing the text and preparing the
English version.


\begin{thebibliography}{9}

\bibitem{Bartholdi}
L.~Bartholdi,
\href{https://doi.org/10.1155/S1073792898000622}{\emph{The growth of Grigorchuk's torsion group}},
Internat. Math. Res. Notices (1998), no.~20, 1049--1054.

\bibitem{BE}
L.~Bartholdi and A.~Erschler,
\href{https://doi.org/10.5802/aif.2902}{\emph{Groups of given intermediate word growth}},
Ann. Inst. Fourier (Grenoble) \textbf{64} (2014), no.~5, 2003--2036.

\bibitem{BIKMNZ}
L.~Bartholdi, V.~Ionin, A.~Kuzminskiy, R.~Mikhailov, V.~Nekrashevych and T.~Zheng,
\emph{Groups of growth of order at most $\exp(n^{3/4+\varepsilon})$},
\href{https://arxiv.org/abs/2612.45076v1}{arXiv:2612.45076v1} (2026).

\bibitem{Brieussel}
J.~Brieussel,
\href{https://doi.org/10.1007/s13370-013-0182-2}{\emph{Growth behaviors in the range $e^{r^\alpha}$}},
Afr. Mat. \textbf{25} (2014), no.~4, 1143--1163.

\bibitem{Grigorchuk}
R.~I.~Grigorchuk,
\href{https://doi.org/10.1070/IM1985v025n02ABEH001281}{\emph{Degrees of growth of finitely generated groups, and the theory of invariant means}},
Math. USSR-Izv. \textbf{25} (1985), no.~2, 259--300.

\bibitem{KP}
M.~Kassabov and I.~Pak,
\href{https://doi.org/10.4007/annals.2013.177.3.7}{\emph{Groups of oscillating intermediate growth}},
Ann. of Math. (2) \textbf{177} (2013), no.~3, 1113--1145.

\bibitem{Zheng}
T.~Zheng,
\emph{On FC-central extensions of groups of intermediate growth},
\href{https://arxiv.org/abs/2001.07814}{arXiv:2001.07814} (2020).

\end{thebibliography}
\end{document}